\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,microtype}
\usepackage[a4paper,textwidth=154mm,textheight=238mm,centering,headheight=14pt,headsep=6mm]{geometry}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}

\hypersetup{
  pdftitle={Sharp concentration in complete real eigenbases on the quaternionic projective plane},
  pdfauthor={Rejnaldo Narkaj}
}
\numberwithin{equation}{section}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{prop}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{remark}

\newcommand{\HH}{\mathbb H}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\R}{\mathbb R}
\newcommand{\Sp}{\mathrm{Sp}}
\newcommand{\cH}{\mathcal H}
\newcommand{\cN}{\mathcal N}
\newcommand{\cB}{\mathcal B}
\newcommand{\ii}{\mathrm i}
\newcommand{\dd}{\,d}
\newcommand{\tr}{\operatorname{tr}}
\newcommand{\dist}{\operatorname{dist}}
\newcommand{\HP}{\mathbb H P^2}
\newcommand{\eps}{\varepsilon}
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\la}{\lambda}

\allowdisplaybreaks[2]
\title[Sharp concentration on the quaternionic plane]{Sharp concentration in complete real eigenbases\\ on the quaternionic projective plane}
\author{Rejnaldo Narkaj}

\begin{document}

\begin{abstract}
On the quaternionic projective plane we construct a real orthonormal basis of each Laplace eigenspace of degree $k$ with all its $L^1$ norms comparable to $k^{-7/4}$. We first bound the mean square of the coherent coefficient norm. The construction uses four independent row variables and three spin variables, ordering five gaps by size before choosing the directions of the windows. The continuous approximations to the upper branching coefficients form two orthogonal columns; near the face where the first spin collapses, two complementary pairs of rows in these columns recover three angles, giving summability at the endpoint. As consequences of the uniform coherent bound, the same bases attain the sharp norm profile $\norm{f}_p\asymp k^{\frac{7}{2}(\frac{1}{2}-\frac{1}{p})}$ for every $1\le p\le\infty$ and the optimal spectral-order sums $b_p(\HP,M)\asymp_p M^{1-\frac{7}{16}(\frac{1}{p}-\frac{1}{2})}$ for $1\le p\le 2$. Moreover, each basis element concentrates its $L^2$ mass in $O(\eps^{-1})$ geodesic tubes of radius $O(\sqrt{\log(2/\eps)/k})$, and every weak spatial limit of sequences with coherent norm uniformly bounded by $B$ is a purely atomic mixture $\sum_j w_j\sigma_{\gamma_j}$ of closed geodesic measures satisfying $\sum_j\sqrt{w_j}\le B$, with every such mixture realizable by real eigenfunctions.
\end{abstract}

\maketitle

\section{The endpoint}\label{sec:endpoint}
Let $X=\HP$ carry the quotient metric from the unit sphere in $\HH^3$ and invariant probability measure. Write $\cH_k$ for the real eigenspace with eigenvalue $4k(k+5)$ of the positive Laplacian. Its pullback consists of the right $\Sp(1)$-invariant spherical harmonics of degree $2k$.

\begin{theorem}\label{main}
There are absolute constants $c,C>0$ such that for every $k\ge1$ there is a real orthonormal basis $\cB_k$ of $\cH_k$ satisfying
\[
 c k^{-7/4}\le \norm{f}_{L^1(X)}\le C k^{-7/4}
 \qquad(f\in\cB_k).
\]
\end{theorem}

The lower bound holds for every unit eigenfunction at this level by Sogge's spectral cluster estimate \cite{S88} and the $L^1$ bound of Sogge and Zelditch \cite{SZ11}. The issue is the upper bound on the entire eigenspace.

\subsection*{Context and scope}
The question of which compact Riemannian manifolds admit complete orthonormal eigenbases whose elements exhibit extreme $L^p$ behavior goes back to Sogge and Zelditch \cite{SZ12}---who showed that on compact surfaces with aperiodic geodesic flow every eigenbasis has a density-one subsequence with submaximal $L^4$ growth---and to Steinerberger's open problem on sums of eigenfunction norms across an orthonormal basis \cite{St}. On round spheres $S^n$ ($n\ge 2$), the topic saw rapid progress in late 2026: Han \cite{Han} constructed complete orthonormal bases of spherical harmonics saturating maximal $L^p$ growth ($2<p\le p_n$ and $p\ge p_n$) via restricted invertibility, while on the opposite, delocalized side, uniformly $L^\infty$-bounded orthonormal bases were established on spheres by He, Wang, Zhang and Zhu \cite{HWZZ} and Dai and Ran \cite{DR}, and for holomorphic sections on complex projective manifolds by Sun \cite{Sun}. Earlier uniform $L^1$ and $L^p$ concentration results for complete real eigenbases on spheres and real and complex projective spaces appear in \cite{Davis,I}. By contrast, random orthonormal eigenbases delocalize: on spheres almost every Haar basis is uniformly bounded in $L^p$ for all $p<\infty$ \cite{BL}, and on $\HP$ every element of a random Haar basis of $\cH_k$ satisfies $\norm{u}_1\to\sqrt{2/\pi}$ almost surely (Section~\ref{sec:consequences}).

All previously resolved complete-basis constructions for maximal concentration ($S^d$, $\R P^d$, $\C P^m$, and $\HH P^1\simeq S^4$) rely on abelian circle fibrations or multiplicity-free branching chains. On the quaternionic projective plane, the Hopf fibration $\Sp(1)\hookrightarrow S^{11}\to\HP$ is non-abelian and the symplectic branching $\Sp(3)\downarrow\Sp(2)\times\Sp(1)$ carries genuine multiplicity geometry (compare \cite{Mol,Har} on symplectic branching and coadjoint orbits, and \cite{CC,ACMM} on harmonic analysis on quaternionic spheres). Theorem~\ref{main} is the first complete-basis endpoint concentration theorem on a non-abelian compact rank-one symmetric space.

A further structural distinction concerns the mechanism of proof. Restricted invertibility yields $L^p$ lower bounds for $2<p\le p_c$ without preventing a fixed fraction of the $L^2$ mass from spreading uniformly or bounding $\norm{f}_1$. Here we instead establish a uniform bound $\cN_k(f)\le B$ on the coherent coefficient norm across the entire basis \eqref{eq:unifcoh}. As derived in Section~\ref{sec:consequences}, this single estimate simultaneously implies:
\begin{enumerate}
\item the sharp two-sided norm profile $\norm{f}_p\asymp k^{\frac{7}{2}(\frac{1}{2}-\frac{1}{p})}$ for every $1\le p\le\infty$ (Corollary~\ref{cor:profile}), attaining Sogge's exponent for $2<p\le p_c=18/7$ while remaining below the zonal $L^\infty$ rate $k^{7/2}$, consistent with the incompatibility between geodesic scarring and maximal $L^\infty$ growth \cite{Gal,CG21,CG23};
\item the sharp spectral-order sums $b_p(\HP,M)\asymp_p M^{1-\frac{7}{16}(\frac{1}{p}-\frac{1}{2})}$ for $1\le p\le 2$ (and $b_1(\HP,M)\asymp M^{25/32}$);
\item quantitative $L^2$ localization of every basis vector in $O_B(\eps^{-1})$ geodesic tubes of radius $O_B(\sqrt{\log(2/\eps)/k})$ (Proposition~\ref{prop:tube}), realizing the extreme opposite of the Kakeya--Nikodym non-concentration regime \cite{S11,BS15};
\item a complete characterization of weak spatial limits (Proposition~\ref{prop:limits}): whereas on compact rank-one symmetric spaces and Zoll manifolds arbitrary flow-invariant probability measures occur as quantum limits of individual eigenfunction sequences \cite{JZ,Mac}, no sequence chosen one vector per level from $\cB_k$ can equidistribute, and every weak spatial limit is a purely atomic mixture $\sum_j w_j\sigma_{\gamma_j}$ of closed geodesic measures with $\sum_j\sqrt{w_j}\le B$.
\end{enumerate}

The construction builds on the coherent coefficient method of \cite{IV} and on local cosine folding bases \cite{CM,AWW} as adapted to spheres in \cite{Davis}. A bound on the largest cost after redistribution on a subspace of relative dimension $1-\delta$ need not control the cost on its successive orthogonal differences. We construct all the pieces at once by partitioning the labels of an orthogonal branching basis. The key estimate is a summable bound \emph{before} any redistribution.

Put $N=k+5$, $R=\sqrt N$, $V_k=\cH_k\otimes\C$ and $D=\dim_\C V_k$. Throughout, constants may depend on fixed moment orders. All group integrals use probability measure. We take inner products linear in their first argument.

\subsection{Coherent comparison}\label{subsec:coherent}
In complex coordinates $q_j=z_j+w_j\mathbf j$ on $\HH^3$, the polynomial $Q=2(z_1 w_2-z_2 w_1)$ is a minor invariant under right $\Sp(1)$. The power $Q^k$ is harmonic. It is an extreme weight vector of weight $k\omega_2$ up to Weyl conjugacy for $G=\Sp(3)$, as the first two coordinate functionals span an isotropic coordinate plane in the defining complex representation. We choose positive roots accordingly. Its span under $G$ is $V_k$. Here are dimension details. In degree $2k$ the weight-zero dimension minus the weight-two dimension for the right $\Sp(1)$ on polynomials is
\[
 b_k=\binom{k+5}{5}^2-\binom{k+6}{5}\binom{k+4}{5}.
\]
The six positive and six negative weight coordinates give this formula. Harmonic projection gives $D=b_k-b_{k-1}$. This agrees with the Weyl dimension of the partition $(k,k,0)$,
\[
 D=\frac{2k+5}{20}\binom{k+4}{3}\binom{k+3}{3}\asymp N^7 .
\]
This also follows from the quaternionic harmonic decomposition in \cite{ACMM}.

For the unit normalization $v$ of $Q^k$, one has $\norm{v}_1\asymp R^{-7/2}$. In fact, for the two complex rows of length two let $a$ be the squared norm of the first and $b$ the squared norm of the projection of the second onto the complex line perpendicular to the first. Then $(a,b,1-a-b)$ has the Dirichlet law of parameters $(2,1,3)$, by the normalized complex Gaussian model of spherical measure. Since $\abs{Q}=2\sqrt{ab}$,
\begin{equation}\label{eq:Qmoments}
 \int_X |Q|^\ell\dd x
 =2^\ell\frac{\Gamma(6)\Gamma(2+\ell/2)\Gamma(1+\ell/2)}{\Gamma(6+\ell)}
 \asymp (1+\ell)^{-7/2}
\end{equation}
by Stirling's formula. For $v_g=gv$ set
\begin{equation}\label{eq:cohdef}
 \cN(f)=D\int_G|\ip{f}{v_g}|\dd g .
\end{equation}
Schur orthogonality gives
\begin{equation}\label{eq:schur}
 f=D\int_G\ip{f}{v_g}v_g\dd g
\end{equation}
and hence $\norm{f}_1\lesssim R^{-7/2}\cN(f)$. Physical conjugation preserves $\cN$, since the highest and lowest lines are Weyl translates.

\begin{prop}\label{mean}
There is a real orthonormal basis $(f_j)_{j=1}^D$ of $\cH_k$ with
$\sum_j\cN(f_j)^2\lesssim D$.
\end{prop}

To deduce Theorem~\ref{main}, let $B_0$ be the root mean square of these costs. For every $c_j=\cN(f_j)>2B_0$ reserve a group of size the next power of two at least $(c_j/2B_0)^2$. Their total size is at most $D/2$. Complete the disjoint groups using vectors of cost at most $2B_0$. In each group put the exceptional input on the constant row of the orthogonal Haar matrix. It contributes at most $2B_0$ to each output. The other rows contribute at most $2B_0\sum_{l\ge1}2^{-l/2}$ since each column meets one wavelet of each length. This yields a real orthonormal basis $\cB_k$ satisfying the uniform coherent bound
\begin{equation}\label{eq:unifcoh}
 \cN(f)\le B \qquad(f\in\cB_k,\ k\ge1)
\end{equation}
with an absolute constant $B\ge1$, and in particular proves Theorem~\ref{main}.

Sections~\ref{rows}--\ref{sum} are devoted to the proof of Proposition~\ref{mean}. In Section~\ref{sec:consequences} we derive from \eqref{eq:unifcoh} the full $L^p$ norm profile of $\cB_k$ (Corollary~\ref{cor:profile}), the sharp spectral-order sums and comparison with random Haar bases, quantitative localization in geodesic tubes (Proposition~\ref{prop:tube}), and the characterization of weak spatial limits of sequences with bounded coherent norm (Proposition~\ref{prop:limits}).

\section{Rows and elementary moves}\label{rows}
Split the three quaternionic coordinates into the pair $1,2$ and the line $0$. Denote by $F_m=\mathrm{Sym}^m\C^2$ the spin with highest integer $m$. Under $\Sp(2)\times\Sp(1)$ the restriction of $V_k$ is
\[
 \bigoplus_{0\le B\le A\le k} V^{(2)}_{A,B}\otimes F_{A-B}.
\]
Inside a parent $(A,B)$ put $m=A-B$. Restriction of the first factor to the two lines gives
\[
 \bigoplus_{i=0}^m\ \bigoplus_{j=0}^B F_{i+j}\otimes F_{m-i+j}.
\]
Call $\la=(A,B,i,j)$ a row. Its three spin labels are
$h_0=m$, $h_1=i+j$, $h_2=m-i+j$, and $H_l=h_l+1$.

Both restrictions can be checked by Cartan multiplication. The restrictions of the primitive second exterior power of $\C^6$ contain the three types $((0,0),0),((1,0),1),((1,1),0)$. Products of highest vectors with multiplicities $k-A,m,B$ give the first list. For the second list the defining representation gives $(1,0),(0,1)$, and the primitive second exterior power of $\C^4$ gives $(1,1),(0,0)$. Use multiplicities $i,m-i,j,B-j$. The projections of these products onto the Cartan component are nonzero since their coefficients against a translated highest tensor are products of nonzero real analytic functions. Exhaustion follows by summing dimensions,
\[
 \sum_{i,j}H_1H_2=d(A,B)=\frac{(m+1)(A+B+3)(A+2)(B+1)}6,\qquad
 \sum_{B\le A\le k}(m+1)d(A,B)=D .
\]
The first identity follows by summing two quadratics, the second by first summing at fixed $A$ to obtain $b_A-2b_{A-1}+b_{A-2}$, with negative subscripts zero.

The five positive gaps are
\begin{equation}\label{gaps}
 N(x,y,z,p,q)=(k-A+1,B-j+1,j+1,m-i+1,i+1).
\end{equation}
Every positive integer composition of $N$ occurs exactly once. Set
\[
 U=y+z,\enspace h=p+q,\enspace V=x+h,\enspace w=U+h,\enspace
 r=z+q,\enspace s=z+p,\enspace J_0=z+h,\enspace C_0=w+U .
\]
Thus $H_0=Nh-1,\ H_1=Nr-1,\ H_2=Ns-1$.

\subsection{Spin conventions}
In $F_d$ use the unit ladder $e_t$, $0\le t\le d$, with $J_z e_t=(t-d/2)e_t$ and $J_+ e_t=\sqrt{(d-t)(t+1)}e_{t+1}$. Coupling with $F_1$ changes $d$ by $\epsilon=\pm1$ and $t$ by $(\epsilon+\rho)/2$ for the weight $\rho=\pm1$. The two normalized projections have coefficients
\begin{equation}\label{cg}
 (C^\epsilon_\rho(d,t))_{\rho,\epsilon}
 =\frac{1}{\sqrt{d+1}}
 \begin{pmatrix}\sqrt{t+1}&-\sqrt{d-t}\\ \sqrt{d-t+1}&\sqrt{t}\end{pmatrix}.
\end{equation}
These follow by lowering the highest vectors of the two summands. A missing summand is omitted.

On each of the defining doublets let $\omega(e_+,e_-)=1$. For distinct blocks $a,b$ let $Z_{ab}(\rho,\sigma)$ send $\xi$ to
$\omega(e_{a,\rho},\xi_a)e_{b,\sigma}+\omega(e_{b,\sigma},\xi_b)e_{a,\rho}$.
We use the same letter for its action on $V_k$. These components satisfy
$Z_{ab}(\rho,\sigma)^*=-\rho\sigma Z_{ab}(-\rho,-\sigma)$.
The relevant families are $X=Z_{12}$ and $Y_l=Z_{l0}$, $l=1,2$. On a prescribed row edge the matrix is a scalar times the two coefficients in \eqref{cg}, with identity on the unused spin. This is multiplicity one for the two doublets.

To see reality let $\Omega e_{a,\rho}=\rho e_{a,-\rho}$ and let $\mathfrak j$ be physical conjugation. The involution $\pi(\Omega)\mathfrak j$ preserves every row and weight line. Its action on the complex Lie algebra is compact conjugation followed by $\operatorname{Ad}\Omega$, fixing the components above and the ladder lowering operators. Choose fixed unit highest vectors in the rows and lower. For an edge changing spins by $(\epsilon,\eta)$, with source and target dimensions $d_0,d_1$, the reverse reduced coefficient is
\begin{equation}\label{reverse}
 c_{\mathrm{rev}}=-\epsilon\eta\sqrt{d_1/d_0}\ c .
\end{equation}
This follows by taking the adjoint in \eqref{cg}.

\section{Exact coefficients and compatible signs}\label{algebra}
This section gives the algebra behind the two angular estimates. The factors in the formulas are important even for gaps consisting of a single lattice site. For clarity all the coefficients in this section are unscaled.

\subsection{The lower edges}
Use $u=m/2+j$, $v'=i-m/2$. A lower edge changes just one of $u,v'$ by a unit. Set
\[
 a=A+2,\quad b=B+1,\quad c=a+b,\quad d=a-b,\qquad
 F(t)=(c^2-t^2)(d^2-t^2).
\]
The two forward coefficients can be made positive, with squares
\begin{equation}\label{low}
 c_{u+}^2=\frac{-F(2u+3)}{16(H_1+1)(H_2+1)},\qquad
 c_{v'+}^2=\frac{F(2v'+1)}{16(H_1+1)(H_2-1)} .
\end{equation}
All coefficient formulas on an edge are evaluated only for a legal move, with absent entries set to zero.

Here is a derivation. Use the invariant metric $-\tr(TS)/2$ on the defining symplectic Lie algebra. For an edge from $\la$ to $\mu$ put $M_{\la\mu}=H_1' H_2' c_{\mu\la}^2$, with primes at the target. This quantity is symmetric by \eqref{reverse}. Write
\[
 \Delta=((A+B)/2)((A+B)/2+3)+(m/2)(m/2+1)-u(u+2)-(v')^2.
\]
The sum of $X_{\rho\sigma}^* X_{\rho\sigma}$ equals the difference of the parent and terminal Casimirs, namely $2\Delta$. The same sum weighted by the component sign on spin $l$ equals $-4J_z^{(l)}$, by pairing opposite components and taking their brackets in the defining matrices. On a highest vector, summing the squares in \eqref{cg} over $\rho$ gives $(H_l+\epsilon_l)/H_l$, and the signed sum is $\epsilon_l h_l/H_l$. It follows that
\[
 \sum_\mu M_{\la\mu}=2H_1H_2\Delta,\qquad
 \sum_{\epsilon_l=+} M_{\la\mu}
 =\frac{(H_l+1)H_1H_2}{H_l}(\Delta-H_l+1).
\]
For $h_l=0$ the two equations coincide. Substitution of
$(-F(2u+3),-F(2u+1),F(2v'+1),F(2v'-1))/16$
in the order $u+,u-,v'+,v'-$ gives these sums by expanding the two quadratic factors. At a missing edge the corresponding numerator vanishes. Induct on $h_1$ to see uniqueness. The decreasing edges are known by symmetry. The $l=2$ sum determines $u+$ and the $l=1$ sum then gives $v'+$.

For signs, the bracket of $X_{+,-}$ and $X_{+,+}$ has zero projection to the opposite corner of a forward square. Its two paths both increase $h_1$ twice. On the other spin let $n=h_2\ge1$. With $L,M$ the products in the orders $u+,v'+$ and $v'+,u+$, respectively, applying \eqref{cg} to a highest vector gives
\begin{equation}\label{square}
 \sqrt{(n+1)/(n+2)}L=-L/\sqrt{(n+1)(n+2)}+\sqrt{n/(n+1)}M .
\end{equation}
Thus the two products have the same sign. Propagating signs from $i=j=0$ makes both forward coefficients positive in each parent.

\subsection{The upper edges}
The parent changes by $A\pm$ or $B\pm$. Write $l\epsilon$ if $h_l$ changes by $\epsilon$ and the other terminal label in the pair is fixed. The following table gives target $(i',j')$ and signs for the two forward moves. All signs hold simultaneously.
\begin{equation}\label{moves}
\begin{array}{c|cc|cc}
 & A+ &\text{sign}& B+ &\text{sign}\\ \hline
1+ &(i+1,j)&+&(i,j+1)&+\\
1- &(i,j-1)&-&(i-1,j)&+\\
2+ &(i,j)&-&(i-1,j+1)&+\\
2- &(i+1,j-1)&+&(i,j)&+
\end{array}
\end{equation}
Here and below the labels $l\epsilon$ denote changes of highest integers, independently of magnetic weights. For $l=1$ the forward squares equal the four entries in the following table multiplied by $L_A$ or $L_B$ according to the column:
\begin{align}
 L_A&=\frac{(k-A)(k+A+5)}{(m+2)c(c+1)},&
 L_B&=\frac{(k-B+1)(k+B+4)}{mc(c+1)},\label{upper}
\end{align}
\[
\begin{array}{c|cc}
 & A+ & B+\\ \hline
1+ &\dfrac{(i+1)(B+i+2)(m+j+2)(A+j+3)}{i+j+2}
 &\dfrac{(m-i)(B+i+2)(j+1)(A+j+3)}{i+j+2}\\[2mm]
1- &\dfrac{(m-i+1)(A-i+2)j(B-j+1)}{i+j}
 &\dfrac{i(A-i+2)(m+j+1)(B-j+1)}{i+j}
\end{array}
\]
For $l=2$ replace $i$ by $m-i$ in the squares.

\subsection{Proof of the upper formulas}
For a representation $W$ write $H_W(T)=-\ii\,d\pi_W(T)$ and denote the defining representation of $\Sp(n)$ by $E_n$. The coupling operator
$\sum_T H_{E_n}(T)\otimes H_W(T)$, with $T$ an orthonormal Lie basis, is half the difference between the total and individual Casimirs. The defining weights are a single Weyl orbit. Multiplying the alternating character numerator for a partition $\lambda$ by the defining character gives the dominant $\lambda\pm e_l$ once each, since illegal steps hit a shifted wall. The Casimir eigenvalue $\ip{\lambda}{\lambda+2(n,n-1,\dots,1)}$ then gives coupling eigenvalues $\lambda_l+1-l$ and $-\lambda_l-2n-1+l$.

First couple $E_3$ to $V_k$. The only steps are $+e_1,-e_2,+e_3$. Thus the operator $L$ satisfies $f(L)=0$ for
\[
 f(t)=(t-k)(t+k+5)(t+2)=t^3+7t^2+\cdots .
\]
Under $E_3=E_2\oplus E_1$ write $L=\left(\begin{smallmatrix}P&T^*\\T&Q_0\end{smallmatrix}\right)$. Denote the source and target parents by $\alpha,\beta$. On the copy of $V^{(2)}_\beta\otimes F_m$ over the source, $P$ has eigenvalue $t-2$, where $t=a$ for $A+$ and $t=b$ for $B+$. Equivariance sends that copy under $T$ to the corresponding copy over the target with $Q_0$ eigenvalue $-m-3$ or $m-1$, respectively. Compressing the cubic on a unit vector $\xi$ in the first copy gives
\[
 0=f(t-2)+(A+B+4)\norm{T\xi}^2 .
\]
Indeed the extra cubic terms are $PT^*T+T^*TP+T^*Q_0T$, and the quadratic term contributes $7T^*T$.

The off-diagonal block on the defining representation has Hilbert--Schmidt inner product $\delta_{\mu\nu}$ for an orthonormal real basis of the complement. This follows by taking the trace on both blocks, using the quaternionic structure to make the mixed trace real. Thus the squared Hilbert--Schmidt norm of the corresponding block of $T$ is the sum of those of the eight generator components on that parent edge. The component family is the defining doublet product $E_2\otimes E_1$, with the $Y_l$ orthonormal in its complexification. The equivariant map to the target is a scalar times the tensor product of the normalized coupling projections. Its squared Hilbert--Schmidt norm is that scalar squared times $d(\beta)(m'+1)$. The copy used for the cubic has dimension $d(\beta)(m+1)$. Hence the squared scalar is
\begin{equation}\label{topscalar}
 g_t^2=\frac{m+1}{m'+1}\frac{-f(t-2)}{A+B+4}.
\end{equation}

It remains to split the $E_2$ projection over terminal channels. At fixed output dimensions $R_1,R_2$ the channels have input dimensions $(R_1-\epsilon,R_2)$ or $(R_1,R_2-\eta)$. Put $Z=R_1+R_2$, $W=R_1-R_2$ and
\[
 U_*^2=F(W)/(16R_1R_2),\qquad V_*^2=-F(Z)/(16R_1R_2)
\]
with nonnegative roots. In the order of \eqref{moves}, the restriction of $P+2$ on present channels is the corresponding submatrix of
\begin{equation}\label{couple}
 M=\begin{pmatrix} R_1&0&-U_*&V_*\\0&-R_1&V_*&U_*\\
 -U_*&V_*&R_2&0\\V_*&U_*&0&-R_2\end{pmatrix}.
\end{equation}
The diagonal is the rank-one coupling formula. For the mixed entries expand $\sum_{\rho,\sigma}Z_{12}(\rho,\sigma)^*\otimes X_{\rho\sigma}$.
On the first spin the normalized inclusion followed by projection gives one. On the second spin, for $n=R_2-1$ and any ladder index $l$, omitting terms with an illegal intermediate index, \eqref{cg} gives
\[
 \sum_{\sigma=\pm1}\sigma C_\sigma^{-\eta}(n,l)
 C_{-\sigma}^{\eta}(n-\eta,l+(\sigma-\eta)/2)
 =-\eta\sqrt{(R_2-\eta)/R_2}.
\]
Multiplying by the lower coefficient for changes $(\epsilon,-\eta)$ gives the displayed matrix by \eqref{low} and \eqref{reverse}.

When a channel exists, $d\le Z\le c$, $|W|\le d$, and $Z,W\equiv d\bmod 2$. Channel $1+$ requires $Z>d,W>-d$, and $1-$ requires $Z<c,W<d$. The conditions for $2\pm$ replace $W$ by $-W$. These tests follow by substituting the input labels into the branching rule. Every entry between a present and an absent channel vanishes in \eqref{couple}, since $U_*=0$ or $V_*=0$ at the corresponding wall. Thus powers can be computed before restriction.

The eigenvalues on present channels are among $\pm a,\pm b$. For $t$ one of them let $b_*$ be the other absolute value. The projection is $(M+tI)(M^2-b_*^2 I)/(2t(t^2-b_*^2))$. Its diagonal at $1\epsilon$ is
\[
 \frac{((t+\epsilon R_1-R_2)^2-b_*^2)((t+\epsilon R_1+R_2)^2-b_*^2)}
 {16t\epsilon R_1(t^2-b_*^2)} .
\]
For instance, the diagonal of the cube at $1+$ is $R_1^3+(2R_1+R_2)U_*^2+(2R_1-R_2)V_*^2$. Expanding gives the formula. The projection has rank one when the child and its prescribed output occur. Its diagonal gives the squared component of the normalized coupling vector. Multiplication by \eqref{topscalar} and substitution of the outputs of \eqref{moves} give \eqref{upper} and its table. In particular every legal entry is nonzero.

\subsection{Signs over the entire array}
For a fixed parent edge and channel $l\epsilon$, the legal sources form a translated rectangle intersection in $(i,j)$. Between two neighbors orient the lower move to change $h_l$ by $\epsilon$. Commute this lower component with $Y_l$ and project onto the final row with total change $2\epsilon$ at $l$. The bracket is an upper component and vanishes on that projection. The two paths are forced. Taking component weights equal to the requested changes on highest vectors makes the projection factors positive by \eqref{cg}. The lower signs agree across parents, so the upper sign is constant on the rectangle.

Temporarily make $1+$ positive on one forward parent edge. The defining matrices give the two identities
\[
 [X_{+,-},Y_2(+,\theta)]=-Y_1(+,\theta),\qquad
 [X_{+,+},Y_2(-,\theta)]=Y_1(+,\theta).
\]
For $A+$ use the first on the highest vector at $i=m,j=B$ with $\theta=+$. The first action of $X$ vanishes because $h_1=A$ is maximal. The only path to the specified target is $2+$ followed by $v'+$. Thus $2+$ is negative. For $B+$ use the second at $i=0,j=B$ with $\theta=-$. Here $h_2=A$ is maximal and the upper channel $2+$ is illegal. The path $2-$ followed by $u+$ makes $2-$ positive.

To compare the remaining channels take two-dimensional output blocks in \eqref{couple}. The vector of reduced coefficients at fixed output lies on the eigenline of the child. For $A+$ and $B\ge1$, the outputs $(Z,W)=(d+2,\pm d)$ have respectively the pairs $(1+,2-)$ and $(1-,2+)$. The mixed entry is $V_*>0$ and $a$ exceeds the two diagonals, giving equal signs in each pair. For $B=0$ the two decreasing channels of $A+$ are absent. For $B+$ the outputs $(c,2-d)$ and $(d,2-d)$ have pairs $(1+,2+)$ and $(1-,2-)$. In the first pair the mixed entry is $-U_*<0$ and $b<R_1=b+1$. In the second it is $U_*>0$ and $b>-R_1$. Both pairs have equal signs. These comparisons give \eqref{moves} up to one sign per parent edge.

There remains one free sign per parent. On a parent square based at $A<k$, $m\ge1$, start at $i=j=0$ and take $1+$ twice. Both orders end at $i'=j'=1$. The bracket of the two $Y_1$ components stays in the block subalgebra and cannot reach $(A+1,B+1)$. The highest vector calculation on spin zero is precisely \eqref{square} with $n=m$. Thus the two products have equal sign. Since every increasing path can be put in the order with all $A+$ first by adjacent legal interchanges, propagation from $(0,0)$ makes every $1+$ positive. This finishes the global choice of signs.

\section{Continuous coefficients and scales}\label{continuous}
From here on we divide generator entries by $N$. To approximate them on a box we use smooth positive formulas on \emph{all} the padded gaps, including the first lattice site. The error will be absolute, so that a transition may disappear at a boundary.

For the $u+,v'+$ edges put
\[
 L_u^2=\frac{yz(w+z)J_0}{rs},\qquad
 L_v^2=\frac{pq(U+p)(U+q)}{rs}.
\]
For the four upper channels where $h_0$ increases, write $\mathbf a,\mathbf b$ for the columns corresponding to $A+$ and $B-$. Their signs are $(+,-,-,+)$ and $(-,+,-,+)$, respectively, in the order of \eqref{moves}. In family 1 put
\begin{align}
 (a_{1+}^2,a_{1-}^2)&=\frac{x(1+w)}{hC_0^2r}
 \big(q(U+q)J_0(w+z),\ p(U+p)zy\big),\label{proxa}\\
 (b_{1+}^2,b_{1-}^2)&=\frac{V(1+U)}{hC_0^2r}
 \big(q(U+p)J_0 y,\ p(U+q)z(w+z)\big).\label{proxb}
\end{align}
For family 2 interchange $p,q$, thus also $r,s$. For a reversed edge use the same magnitude and the sign of \eqref{reverse}. To obtain these formulas retain the linear parts of the padded factors in \eqref{low} and \eqref{upper}, together with their signs. For example, on $B-$ the common multiplier for the unscaled squares is
\[
 \frac{(k-B+2)(k+B+3)}{(m+2)(c-1)c}.
\]
The two remaining factors are $(i+1)(A-i+1)(m+j+2)(B-j)/(i+j+2)$ and $(m-i+1)(B+i+1)j(A+j+2)/(i+j)$, by \eqref{reverse}. In particular all shifts suppressed in the positive factors are bounded constants in integer units. A dimension ratio on reversing an edge has leading value one.

\begin{lemma}\label{orth}
The two upper columns satisfy
\[
 \mathbf a\cdot\mathbf b=0,\qquad
 \norm{\mathbf a}^2=x(1+w)w/C_0,\qquad
 \norm{\mathbf b}^2=V(1+U)U/C_0 .
\]
When $q\ge p$ one has $|a_{1+}|\gtrsim\sqrt x$.
\end{lemma}
\begin{proof}
After removal of the common radical, the cross term is
$-(qJ_0+pz)/r+(pJ_0+qz)/s=-h+h$.
Adding the squares in \eqref{proxa} and their interchanges gives a numerator, after removing $x(1+w)/(hC_0^2)$, equal to
\[
 (w+z)J_0\left(\frac{q(U+q)}r+\frac{p(U+p)}s\right)
 +zy\left(\frac{p(U+p)}r+\frac{q(U+q)}s\right)=hC_0 w .
\]
The same sum for \eqref{proxb} after removal of $V(1+U)/(hC_0^2)$ is $hC_0 U$, by expansion. Finally $q/h\ge1/2$, $J_0\ge r$ and $U+q\ge w/2$ give the last assertion.
\end{proof}

Define the three error factors
\begin{equation}\label{errors}
 E=\max\left(1,\frac{L_u}{\sqrt{\min(y,z)}},\frac{L_v}{\sqrt{\min(p,q)}}\right),
 \quad E_l=\max\left(\frac1{\sqrt{r_l}},\sqrt{\frac Vh}\right),\quad (r_1,r_2)=(r,s).
\end{equation}
The factor $V$ in the second member of $E_l$ matters when $x,p,q$ tend to zero together.

\begin{lemma}\label{divisor}
Let $L$ be the magnitude of one of the continuous coefficients and $E_*$ its family factor ($E,E_1$ or $E_2$). Then $L\lesssim 1$ and $L/\sqrt{F}\lesssim E_*$ in each of the following cases:
\begin{enumerate}
\item $F$ is a positive affine scale in its factored formula, including those from the reverse dimension ratio,
\item $F$ is any gap altered by the branch,
\item $F$ is the normalized size $h,r,s$ of either spin on which it acts.
\end{enumerate}
\end{lemma}
\begin{proof}
For the lower edges $zJ_0\le rs$ and $pq\le rs$. All relevant factors dominate the corresponding minimum in \eqref{errors}. For family 1 let
$f=qJ_0/(hr)\le1$, so $f/q=1/h+p/(hr)\le1/h+1/r$.
In the order $a_{1+},a_{1-},b_{1+},b_{1-}$ the squares are bounded by constants times
\[
 x f\frac{U+q}{w},\quad
 x\frac ph\frac{U+p}{w}\frac zr\frac yw,\quad
 V f\frac{U+p}{w}\frac yw,\quad
 V\frac ph\frac{U+q}{w}\frac zr .
\]
Each is $O(V)$ since $x\le V$. Dividing by $h$, $r$ or any factor $\gtrsim r$ gives $O(V/h+1/r)$. For division by $p,q,z,y,U+p$ in the expressions where they occur, cancel the corresponding numerator or use the bound for $f/q$. Division by $x$ or $V$ where present costs $O(1)$. These cover the moved gaps as well: in integer units their signed changes are
\begin{equation}\label{shifts}
\begin{array}{c|cc}
 & A+& B-\\ \hline
1+ & q-x & q-y\\
1- & p-x+y-z & p-z\\
2+ & p-x & p-y\\
2- & q-x+y-z & q-z
\end{array}
\end{equation}
where letters now denote unit vectors. Interchanging $p,q$ gives the bounds for family 2.
\end{proof}

\subsection{Coordinates on a dyadic block}\label{prefix}
Place each of the five integer gaps in its bin $[n,2n)$, $n$ a power of two. Order the gaps $g_1,\ldots,g_5$ by increasing bin sizes $n_1\le\cdots\le n_5$, breaking ties once by label. The $g_i$ in this notation are integers, $\sum g_i=N$, so $n_5\asymp N$. Use the four coordinates and widths
\begin{equation}\label{widths}
 t_j=g_1+\cdots+g_j,\qquad T_j=\sqrt{n_j}\qquad(1\le j\le4).
\end{equation}
This unimodular choice has two uses. A unit step of $t_j$ moves just $g_j,g_{j+1}$. Conversely, if a branch moves $t_j$, some gap among $g_1,\dots,g_j$ changes. Consequently for that branch
\begin{equation}\label{translation}
 L/T_j\lesssim E_*/R .
\end{equation}
Also, for every positive affine scale $F$ above, the variation of $NF$ within a fixed multiple of the widths is $O(\sqrt{NF})$ at the center. In fact each incident $T_j$ is at most a constant times $\sqrt{NF}$. The same statements hold on any fixed enlargement by bounded translations. In particular every spin varies by $O(\sqrt{H_l})$.

\section{Long tests and their moments}\label{long}
Within a bin choose a legal row and a magnetic site, denoted by superscript $0$. For each spin choose a sign $\sigma_l=\pm1$ and let $w_l=h_l/2+\sigma_l(t_l^{\mathrm{mag}}-h_l/2)$ be the distance in sites from one pole. Choose that pole so $w_l^0\le h_l^0/2$. Thus $w_l$ is either the usual ladder index or its reversal. Write $W_l=\sqrt{1+w_l^0}$, allowing any comparable width. We use $t=(t_1,\ldots,t_4)$ of \eqref{widths} for rows, and $\mathbf w=(w_0,w_1,w_2)$ for the magnetic coordinates.

Set $\mathcal V=\prod_j T_j\prod_l W_l$. On the full legal lattice consider
\begin{equation}\label{test}
 F_{\xi,\theta}=\mathcal V^{-1/2}
 \chi\left(\left(\frac{t_j-t_j^0}{T_j}\right)_j,
       \left(\frac{w_l-w_l^0}{W_l}\right)_l\right)
 e^{\ii(\xi\cdot t+\theta\cdot\mathbf w)} ,
\end{equation}
where $\chi$ is smooth with a fixed compact support and equals one on a sufficiently large fixed box about zero. The test may cross artificial bin and chart boundaries. Only the original lattice conditions $g_j\ge1$, $0\le w_l\le h_l$ are imposed. Its norm is bounded by counting sites. Constants below may depend on the chosen cutoff.

\subsection{The values of the components at a test}
For a spin $d=h_l^0>0$ with ordinary magnetic label $t'=t_l^{\mathrm{mag},0}$, the matrix of incoming projections at the chosen site after demodulation is
\begin{equation}\label{incoming}
 e^{-\ii\theta_l(\epsilon+\sigma_l\rho)/2}
 \begin{pmatrix}
 \sqrt{t'/d}&-\sqrt{(d+1-t')/(d+2)}\\
 \sqrt{(d-t')/d}&\sqrt{(t'+1)/(d+2)}
 \end{pmatrix}_{\rho,\epsilon}.
\end{equation}
The phase factor acts entrywise. Replace the two entries of the second column before modulation by $-\sqrt{(d-t')/d}$ and $\sqrt{t'/d}$. This gives a unitary matrix $M_l$ since the phases separate into row and column factors. The replacement costs $O(H_l^{-1/2})$. At $d=0$ take the identity. Its phase-free entries are obtained by removing the same entrywise factors as in \eqref{incoming}.

For each family of four components define its frozen values as follows. For each pair of spin increments add the continuous signed coefficients of all incoming branches with these increments, each multiplied by the row character $\exp(-\ii\xi\cdot\Delta t)$ of that move. Apply the tensor product of the two matrices $M_l$ of the family to this four-vector. Denote the entry for a particular component $Z$ by $z_Z$. This definition retains formal branches even at an endpoint. It uses no magnetic phases other than those just specified.

\begin{lemma}\label{mom}
For every fixed integer $b\ge0$, uniformly in both sets of phases,
\[
 \norm{(Z/N-z_Z)^b F_{\xi,\theta}}_2\lesssim_b (E_*/R)^b ,
\]
where $Z$ is any moving component and $E_*$ is its family factor at the chosen row. For each Cartesian generator of a terminal spin the corresponding bound is $O_b(R^{-b})$ after division by $N$, with center independent of $\xi$ on the spin sphere of radius $h_l^0/(2N)$.
\end{lemma}
\begin{proof}
We detail the boundary argument since the thin ends of the simplex are included. Fix a maximum order and enlarge the support by all bounded translations needed for that order. Call an axis active if its width exceeds a sufficiently large fixed constant. An integer gap that can approach zero has bounded central size by the variation bound following \eqref{translation}. Every axis moving it has bounded width. The same holds for a bounded spin. For large spins the support and its translates have $h_l-w_l\gtrsim H_l$ since the width in the spin label is $O(\sqrt{H_l})$. The other endpoint $w_l=0$ can be reached only for bounded $W_l$. Choosing the activity threshold last, every legality condition that can change on the enlargement depends only on inactive axes. These statements also hold for the shifted input of each component.

For an array $G$ extended by zero, let $[G]_b$ be the maximum of the suprema of its differences of orders at most $b$ in active variables, each difference multiplied by the corresponding width. The initial demodulated array has $[G]_b\lesssim_b\mathcal V^{-1/2}$. Denote by $c_\delta(y')$ the normalized incoming coefficient of a single translation $\delta$ at a site $y'$ before modulation, including the two magnetic factors, with a missing input assigned zero. Denote by $c_\delta^0$ its frozen counterpart before modulation. On legal outputs we have, for its continuous magnitude $L$,
\begin{align}
 |c_\delta| &\lesssim L,\qquad
 |c_\delta-c_\delta^0|\lesssim E_*/R,\label{entry}\\
 |T^\alpha\Delta^\alpha c_\delta|&\lesssim_b E_*/R
 \quad(1\le|\alpha|\le b).\label{dif}
\end{align}
Here $T^\alpha$ includes magnetic widths and $\alpha$ uses only active axes. When $\delta$ moves $w_l$, there is also
$|c_\delta|\lesssim L W_l/\sqrt{H_l}$.

To verify these assertions first consider a reduced entry. By the exact formulas it is a signed product of powers of affine factors. The integer argument corresponding to a scale $F$ is $NF+O(1)$ at the center. Its variation is $O(\sqrt{NF})$ on the enlargement. For large $NF$, a scaled derivative of any positive order of its power, relative to the central power, is $O_b((NF)^{-1/2})$: each incident width is $O(\sqrt{NF})$ and the argument is affine. The same bounds hold for differences by integrating derivatives on unit boxes. The order-zero replacement has relative error $O((NF)^{-1/2})$. Small arguments, if present, only vary on inactive axes. On a legal edge they give bounded ratios to the padded values since the nonzero shifted integer factors are at least one. Their absolute replacement error is $O_b(E_*/R)$ by Lemma~\ref{divisor}. If the row edge is missing, a moved gap has bounded integer size and the same lemma bounds the entire continuous entry by $O_b(E_*/R)$. This proves the assertions for reduced entries by the product rule, including the dimension ratios.

For \eqref{incoming} the phase-free factors with a large numerator vary by $O_b(H_l^{-1/2})$ and have scaled differences of positive order bounded by the same quantity. For a small numerator of the form $w_l+O(1)$ its square root varies by $O_b(1)$ on the width $W_l$ and has bounded positive scaled differences when active. At bounded $W_l$ the crude bound suffices. The small numerator occurs precisely for a magnetic shift relative to the chosen pole. A missing input at that pole therefore has frozen coefficient of size $O_b(H_l^{-1/2})$ before multiplication by the reduced amplitude. For bounded $H_l$ all factors are bounded. Applying Lemma~\ref{divisor} to the affected spin gives \eqref{entry}--\eqref{dif}.

After removing the modulation, each summand of the centered operation, up to a constant unit phase, is
\[
 c_\delta(y')\big(G(y'-\delta)-G(y')\big)
       +(c_\delta(y')-c_\delta^0)G(y').
\]
If a positive difference strikes a coefficient use \eqref{dif}. Otherwise telescope the first term one variable at a time on the zero extension. Each row translation costs $O(E_*/R)$ by \eqref{translation}, and each magnetic translation costs $O(L/\sqrt{H_l})=O(E_*/R)$. Inactive coordinates also allow a difference estimate by a constant times the reciprocal width since the width is bounded. Restriction back to legal outputs costs no active differences. Thus the centered map sends the seminorm of order $b+1$ to the one of order $b$ at cost $O_b(E_*/R)$. Iteration and the $O_b(\mathcal V)$ support count give the first assertion.

For the spin generators take unscaled centers $t'-d/2$ and $\sqrt{w_l^0(d-w_l^0)}e^{-\ii\sigma_l\theta_l}$ for $J_z$ and $J_+$, with the conjugate for $J_-$. The ladder coefficient is $O(\sqrt{H_l}W_l)$, and its change from the central value and its scaled differences of positive order are $O_b(\sqrt{H_l})$ by the same square-root estimates. A unit shift costs the reciprocal of $W_l$. The diagonal term has variation $O(\sqrt{H_l})$. Thus the preceding seminorm argument applies to each Cartesian component at cost $O_b(R)$ before division by $N$.
\end{proof}

\subsection{Coherent moments and position volume}
For any normalized generator $T$ put $\zeta_T(g)=\ip{Tv_g}{v_g}$. If $W_g$ is a word of length $b$ in centered generators $T-\zeta_T(g)$, then for every fixed $f$
\begin{equation}\label{words}
 \norm{W_gv_g}^2\lesssim_b N^{-b},\qquad
 D\int_G|\ip{f}{W_gv_g}|^2\dd g\lesssim_b N^{-b}\norm{f}^2 .
\end{equation}
In the highest tensor $v$ there are $k$ identical unit slots. A centered generator is the sum of its centered single-slot actions divided by $N$. A slot used once in the squared norm gives zero, leaving at most $b$ distinct slots. For the integral conjugate to the original tensor and expand the adjoint actions in a fixed Lie basis. There are finitely many fixed words for each $b$ with bounded scalar factors. Schur orthogonality on their translates proves the estimate.

The identity
\begin{equation}\label{binomial}
 (\zeta_T-z)^b\ip{F}{v_g}=
 \sum_{j=0}^b(-1)^j\binom bj
 \ip{(T-z)^{b-j}F}{(T^*-\overline{\zeta_T})^jv_g}
\end{equation}
therefore turns Lemma~\ref{mom} into moment bounds for $|\zeta_T-z|$ at the indicated scales in the measure $D|\ip{F}{v_g}|^2\dd g$. In particular the tests on non-Hermitian components use no joint normality assumption.

For the parent $\Sp(2)$ and each of the three spin groups, form the coadjoint vector of means in $v_g$ of the unscaled Hermitian generators. Write $\mathfrak d(g,\la)$ for the sum of distances from these four vectors to the respective coadjoint orbits of the row weights. Use invariant metrics on these fixed spaces. For $F$ supported within $O(R)$ in row coordinates of $\la$,
\begin{align}
 D\int(1+\mathfrak d(g,\la)/R)^{2b}|\ip{F}{v_g}|^2\dd g
   &\lesssim_b \norm{F}^2,\label{position}\\
 D\,|\{g:\mathfrak d(g,\la)\le tR\}|
   &\lesssim (tR)^4\prod_l(H_l+tR),\qquad t\ge1.\label{volume}
\end{align}
For \eqref{position} first take one group and a unit highest vector in any copy of a type $\mu$, allowing an arbitrary multiplicity vector. Its unscaled generator moments about the highest means are $O_b(R^b)$ in norm by the same slot argument on a tensor of $O(N)$ fundamental factors. Using \eqref{binomial} in each coordinate bounds the moment of distance to the orbit, since the highest means lie on that orbit. The weighted quadratic form is subgroup invariant and acts on each isotypic summand as identity on the irreducible factor times an operator on multiplicities. Testing all highest lines thus suffices. Distinct types are orthogonal for this form. Moving the weight by $O(R)$ changes the orbit distance by $O(R)$. Adding the four resulting estimates proves \eqref{position}.

Distances of coadjoint orbits equal distances of their dominant weights. A closest pair commutes by first variation, and in a common torus the Weyl reflections toward a common chamber maximize the inner product. The four weights recover the row by fixed linear formulas, so a ball of radius $b'\ge1$ accounts for at most $C(b')^4\prod_l(H_l+b')$ dimensions. Expand $1=\norm{v_g}^2$ in a row basis and integrate on the event in \eqref{volume}. For weights within $2tR$ use Schur orthogonality. For the annulus from $2^jtR$ to $2^{j+1}tR$, $j\ge1$, use \eqref{position} about each row there, whose distance on this event is at least $2^{j-1}tR$. Summing with $2b>7$ proves \eqref{volume}.

Impose in addition the three Cartesian spin constraints from Lemma~\ref{mom}, now at tolerance $tR$ in unscaled units. The event in \eqref{volume} is invariant under the three terminal rotations. Averaging over them independently costs at most $C(tR/(H_l+R))^2$ for each spin by the area of a spherical cap. For $h_l^0\le 8tR$ the bound follows by increasing $C$, and otherwise the rotated radius must be comparable to $h_l^0$ to meet the cap. Consequently the measure multiplied by $D$ of the joint position and spin event is bounded by
\begin{equation}\label{caps}
 C t^{13}\frac{R^{10}}{\prod_l(H_l+R)} .
\end{equation}
The centers here are independent of $\xi$.

\section{The four row angles}\label{angles}
Write $\chi_0$ for the character of integer gap displacements furnished by $\exp(-\ii\xi\cdot\Delta t)$, and use the unit-vector notation of \eqref{shifts}. The four characters
\[
 d_1=\chi_0(z-y),\qquad d_2=\chi_0(q-p),\qquad
 \alpha=\chi_0(q-x),\qquad \beta=\chi_0(q-y)
\]
are independent uniform circle variables for Haar $\xi$. Their displacements are the edges of a tree on the five letters and hence an integer basis of the zero-sum lattice. We estimate the fraction of these angles satisfying all moving-component constraints
\[
 |\zeta_{Z/N}(g)-z_Z|\le t E_*/R,\qquad t\ge1
\]
at a fixed $g$ and fixed magnetic phases. By applying the frozen unitary inverses, the lower tests require $L_u d_1$ and $L_v d_2$ to lie in disks of radius $O(tE/R)$ about fixed centers. The four upper tests with spin zero increasing require the entries of
\begin{equation}\label{phase}
 \operatorname{diag}(1,\overline{d_1d_2},\overline{d_2},\overline{d_1})
       (\mathbf a\alpha+\mathbf b\beta)
\end{equation}
to lie in disks of radius $O(tE_l/R)$ in family $l$. This formula follows directly from \eqref{shifts}.

\begin{lemma}\label{angular}
The fraction in question is at most $C t^4 R^{-4}\mathcal P$, where one may always take
\begin{equation}\label{ordinary}
 \mathcal P_0=\frac{E^2 E_1 E_2}{L_uL_v\sqrt{xUV/w}}.
\end{equation}
When $h$ is sufficiently small and
$\min(x,y,z)\gtrsim h^{3/20}$, one can instead take, with $l_0=\min(p,q)$,
\begin{equation}\label{special}
 \mathcal P_1=\left((yU)^{-1/2}+z^{-1/2}\right)
                 \frac{1}{xh\sqrt{x l_0}} .
\end{equation}
The smallness threshold may depend on the fixed implicit constant in the cone condition.
\end{lemma}

\begin{proof}
A disk of radius $a$ on any translate of the unit circle cuts an angular fraction $O(\min(1,a))$. For the ordinary bound suppose $q\ge p$, interchanging the last two spins otherwise. Then $E_1\le E_2$. At fixed $d_1,d_2$ undo the diagonal in \eqref{phase}. By Lemma~\ref{orth}, with $j=1+$,
\[
 \sum_i|a_jb_i-a_i b_j|^2
 =a_j^2\norm{\mathbf b}^2+b_j^2\norm{\mathbf a}^2
 \gtrsim xUV/w .
\]
Choose a maximizing $i$. Eliminating $\alpha$ in this pair of equations restricts $\beta$ to a fraction $O(t E_2/(R\sqrt{UV/w}))$, since all $|a_i|\lesssim\sqrt x$. At fixed $\beta$ the $j$ equation costs $O(t E_1/(R\sqrt x))$. The separate lower disks for $d_1,d_2$ give \eqref{ordinary}.

For the second assertion, $h\ll\min(x,y,z)$ and
\[
 V\asymp x,\quad r,s,J_0\asymp z,\qquad
 w,C_0,U+p,U+q\asymp U .
\]
In the ordered pairs $I_q=(1+,2-)$ and $I_p=(2+,1-)$ let $M_j$ be the restriction of the two columns to $I_j$, where $j=p$ or $q$. Equations \eqref{proxa}--\eqref{proxb} give
\[
 |(M_j)_{11}|,\ |(M_j)_{22}|\asymp\sqrt{xj/h},
 \qquad |(M_j)_{12}|,\ |(M_j)_{21}|\lesssim\sqrt{xj/h}.
\]
The two products in each determinant have opposite signs by the sign table. Hence
\begin{equation}\label{blockdet}
 |\det M_j|\gtrsim xj/h,\qquad \norm{M_j^{-1}}\lesssim\sqrt{h/(xj)}.
\end{equation}
Condition on $d_1$ alone. Multiplying the second row in each ordered pair by $d_1$ leaves $M_q(\alpha,\beta)^t$ and $M_p(\overline{d_2}\alpha,\overline{d_2}\beta)^t$. Both tolerance factors $E_i$ are $O(h^{-1/2})$. The larger of $p,q$ therefore gives two disks of radius $O(t/(R\sqrt{xh}))$ for its two characters. The smaller gives one further disk of radius $O(t/(R\sqrt{x l_0}))$. These three characters are jointly Haar: for $q\ge p$ they are $\alpha,\beta,\overline{d_2}\alpha$, and in the other case they are $\overline{d_2}\alpha,\overline{d_2}\beta,\alpha$. A disk larger than the circle still furnishes a valid upper bound. In particular no positive lower cutoff on $N l_0$ is needed.

Finally $L_u\asymp\sqrt{yU}$ and $L_v\asymp\sqrt{pq}\,U/z$. Thus
\[
 E/L_u\lesssim (yU)^{-1/2}+z^{-1/2},
\]
since $L_v/\sqrt{l_0}\lesssim \sqrt h\, U/z\lesssim 1$. The $d_1$ disk gives the remaining factor. This is the only use of the lower angles in this estimate.
\end{proof}

\begin{prop}\label{longbound}
For either applicable choice of $\mathcal P$ one has
\[
 \sup_\theta\int_{\mathbb T^4}\cN(F_{\xi,\theta})^2\dd\xi
 \lesssim \frac{R^{6}}{\prod_l(H_l+R)}\mathcal P.
\]
\end{prop}
\begin{proof}
Let $\mathcal W$ be one plus the sum of the position distance divided by $R$, the unscaled Cartesian errors divided by $R$, and the moving errors divided by $E_*/R$. Equations \eqref{words}--\eqref{position} and Lemma~\ref{mom} give $D\int\mathcal W^{2b}|\ip{F}{v_g}|^2\dd g\lesssim_b1$. Weighted Cauchy--Schwarz bounds $\cN(F)^2$ by a constant times $D\int\mathcal W^{-2b}\dd g$. On $\mathcal W\le t$, \eqref{caps} controls the position and Cartesian event independently of the row phases. Lemma~\ref{angular} applies at each such $g$. Their product costs $O(t^{17}R^6\mathcal P/\prod_l(H_l+R))$ after averaging in $\xi$. Sum over dyadic $t$ with $2b>17$.
\end{proof}

\section{Orthogonal windows and the cost of the cuts}\label{windows}
We pass from \eqref{test} to an exact basis. The long tests use the original legal lattice. All orthogonal changes of basis up to the final redistribution will be inside disjoint finite sets of labels.

\subsection{An interval construction}
For an integer interval of length $a$ and target $T\ge1$ there is a real orthonormal basis indexed by consecutive pieces of lengths $b$ and by $0\le j<b$ on each piece. In coordinates relative to the left endpoint of the piece it has the form
\begin{equation}\label{cos}
 \sqrt{2/b}\,W(t)\cos\big(\pi(j+1/2)(t+1/2)/b\big).
\end{equation}
The windows are supported on $O(b)$ sites about the piece inside the original interval. Their zero extensions satisfy $|\Delta^s W|\lesssim_s b^{-s}$ for each fixed $s$. We need
\begin{equation}\label{counts}
 b\lesssim T,\qquad \sum b=a,\qquad
 \#\{\text{pieces}\}\lesssim a/T+1+\log(2a).
\end{equation}

For convenience we give the local cosine folding construction (compare \cite{CM,AWW}). Choose the largest $J\ge0$ with $2^J\le T$ and $3\cdot2^J-2\le a$. From each end take lengths $1,2,\ldots,2^{J-1}$ in powers of two. Divide the middle into lengths between $2^J$ and $2^{J+1}$ by distributing the remainder. Adjacent lengths are comparable, and \eqref{counts} follows. Start with \eqref{cos} on each piece with the sharp indicator. Orthogonality follows by summing geometric series. The extended cosine has even reflection at the left half-site and odd reflection at the right half-site.

Take a smooth real function $\psi$ equal to zero on $(-\infty,-1]$ and one on $[1,\infty)$ with $\psi(t)^2+\psi(-t)^2=1$ (use the sine of a smooth angle). At each joint of lengths $b,b'$ use $M=\lfloor\min(b,b')/3\rfloor$. For $0\le d<M$, rotate the two sites at distance $d+1/2$ on the left and right by
\[
 \begin{pmatrix}c_d&s_d\\-s_d&c_d\end{pmatrix},\qquad
 c_d=\psi((d+1/2)/M),\quad s_d=\psi(-(d+1/2)/M).
\]
The site pairs are disjoint. The reflection signs show that each original basis vector now has form \eqref{cos} with window
$\psi((t+1/2)/M_-)\psi((b-t-1/2)/M_+)$ for its two transition widths. Zero widths use the original sharp cut, which occurs only for bounded $b$. The difference estimates follow from these formulas.

\subsection{Row boxes}
On a fixed dyadic block of Section~\ref{prefix} pass to residues modulo four of the four prefix coordinates. Work on one residue at a time in its step counts. The spin labels are now fixed modulo four. Let $d_i$ be one plus the distance in integer units of $g_i$ to the nearer end of its bin, taking both end sites in the bin. For subdivision use the two separate affine distances to the two ends, each padded by one. Start from a covering box of side comparable to $N$. Discard any box with no valid site. For each affine distance whose minimum on the box is less than a large constant times its longest incident nonsingleton side, bisect a longest such side by floor and ceiling, then repeat. Each distance involves at most the two adjacent axes. When all incident axes are singletons the constraint is constant.

At termination every retained box is valid. Its lengths $a_j^0$ satisfy, at each of its sites,
\begin{equation}\label{rowside}
 a_j^0\gtrsim\min(n_j,d_j,d_{j+1}).
\end{equation}
In fact at the last split of an axis the responsible distance varied by at most a constant times the parent side, because that side was longest among incident axes. The same distance throughout the child is then bounded above by a constant times the child length. An axis never split has its covering length. This proves \eqref{rowside}.

\subsection{Magnetic boxes}
On each spin choose either of the strict halves of the ladder or its central singleton if present. A strict half has $w_l=0,\ldots,M_l'-1$, $M_l'=\lceil h_l/2\rceil$. For bounded spins we may first split all incident row axes into singletons and use single magnetic sites: the incident $n_j$ are bounded, so \eqref{rowside} persists. For every other spin orient the row step counts $b_{lj}$ from the corner minimizing its length. This orientation can differ among spins. We have
\[
 M_l'=m_l+\sum_{j=1}^4\alpha_{lj} b_{lj},
 \qquad \alpha_{lj}\ge0,\quad\alpha_{lj}=O(1),\quad m_l\asymp H_l.
\]
This follows from the fixed residues and the comparability of both gaps in the spin throughout the bin. Split $m_l$ nearly equally into four integers $m_{lj}$. Use four consecutive strips of lengths and origins
\begin{equation}\label{strip}
 L_{lj}=m_{lj}+\alpha_{lj}b_{lj},\qquad
 A_{lj}=\sum_{\nu<j} L_{l\nu}.
\end{equation}
Each length is comparable to $H_l$. In the strip coordinate $z_l=w_l-A_{lj}$, the only moving end depends on at most one row axis. The first strip retains the fixed pole at zero. In all later strips $w_l\asymp H_l$. For a central singleton use $z_l=w_l-h_l/2=0$.

On a product of strips start each strict magnetic axis at zero with covering length comparable to $H_l$. Apply the preceding bisection rule to the distances $d'_l=L_{lj}-z_l$ and, on the first strip, also $1+z_l$. A strict moving distance involves its own magnetic axis and at most one row axis, called its attached axis. The last-split argument gives final row and magnetic side lengths
\[
 a_j\gtrsim\min\bigl(a_j^0,\min_{l\text{ attached to }j} d'_l\bigr),\qquad
 a_l^{\mathrm{mag}}\gtrsim\min(H_l,d'_l,1+z_l)
\]
where $1+z_l$ is omitted off the first strip. The spin width $W_l$ is comparable throughout each final box, so we fix one common width per spin on that box before making any pieces. All the cuts are disjoint partitions of the legal sites.

\subsection{From averages of tests to an orthonormal basis}
Apply \eqref{cos} on each side of a final box and take products. Use targets $T_j$ in row step counts and $W_l$ in magnetic coordinates, including at the singletons. The step four changes the required plateau by a fixed factor. For a product of pieces let $b_\nu$ be their lengths and $T_\nu'$ the seven targets. Choose representatives before choosing frequencies. On the piece support the long cutoff can be taken equal to one. In fact every row width affecting spin $l$ is $O(\sqrt{H_l})$, so the affine shift of each central strip origin across the pieces is $O(\sqrt{H_l})$, within the magnetic target there. The polar origin is fixed.

With the magnetic frequency indices held fixed, the mean square of $\cN$ over the four row frequency indices of this product is bounded by
\begin{equation}\label{transfer}
 C\prod_{\nu=1}^7 (T_\nu'/b_\nu)
 \ \sup_{\theta}\int_{\mathbb T^4}\cN(F_{\xi,\theta})^2\dd\xi .
\end{equation}
To verify this, separate each cosine into two exponentials. At modulation $\omega$ the Fourier transform of an unnormalized window is dominated by
\[
 K_b(\zeta-\omega)=C_m b(1+b\,\dist(\zeta-\omega,2\pi\Z))^{-m},\quad m>1,
\]
by summation by parts after zero extension. The kernels have bounded mass. Their averages over the $b$ frequency indices for a fixed exponential sign are bounded pointwise, by spacing.

In the chosen chart write $t=t^*+4a$ and $\mathbf z=\mathbf w-c'-Ma$, with constant $c'$ and a bounded integral matrix $M$ accounting for all translations, including the zero singletons. For row and magnetic Fourier variables $\zeta,\eta$ the modulation is a constant times
$\exp(\ii (\zeta-M^t\eta)\cdot t/4+\ii\eta\cdot\mathbf w)$.
Impose $t\equiv t^*\bmod4$ by averaging the $4^4$ residue characters. In this expression use real lifts for the integration variables and the same affine extension on the other cosets, where the mask cancels. Multiplying the inversion formula by the mask and long plateau gives the short vector on every legal site. At fixed $\eta$ the maps $\zeta\mapsto(\zeta-M^t\eta)/4+\gamma$ for the residue frequencies $\gamma$ tile the row torus. The ratio of normalizations is a constant times $\sqrt{\prod_\nu T_\nu'/b_\nu}$. Apply the triangle inequality and then Cauchy--Schwarz in the product kernel measure. Averaging the four row grids bounds their densities, while integrating the magnetic kernels uses only their mass. This proves \eqref{transfer}.

\subsection{Summing the boundary contributions}
Write $\ell(a)=\log(2a)/a$ for $a\ge1$. Weighting each piece by the number $b$ of its frequencies gives, by \eqref{counts},
\[
 \mathbb E(T/b)=\frac{T}{a}\#\{\text{pieces}\}
 \lesssim 1+T\ell(a).
\]
Thus we can allocate the mean square estimate to the sites of each final box with the product of these seven factors. A lower bound $a\gtrsim\min b_i$ allows $\ell(a)\lesssim\sum_i\ell(b_i)$ by monotonicity up to a constant. For a strict magnetic side the initial contribution and the polar contribution are bounded, since $W_l\lesssim\sqrt{H_l}$, and $W_l\asymp\sqrt{1+z_l}$ on the polar strip. Each distance $d'_l$ can occur on its own side and at most one row side. Both targets are $O(\sqrt{H_l})$. Using $1+\sum a_i\le\prod(1+a_i)$ for nonnegative $a_i$, their cost for a fixed row sums to
\[
 \sum_{d=1}^{O(H_l)} (1+C\sqrt{H_l}\ell(d))^2\lesssim H_l ,
\]
since $\sum_{d\ge1}\ell(d)^2<\infty$. Each distance has bounded multiplicity on the fixed ladder. A zero singleton costs $O(\sqrt{H_l})$. The bounds multiply over the three spins, as \eqref{strip} was defined before the final subdivision.

The remaining row factor is bounded, by \eqref{rowside}, by
\begin{equation}\label{rowcharge}
 C\prod_{j=1}^4\big(1+\sqrt{n_j}[\ell(d_j)+\ell(d_{j+1})]\big).
\end{equation}
Its sum on the bin is $O(n_1 n_2 n_3 n_4)$. In each expanded term group the costs according to the gap to which they are assigned. Each of the first three gaps can receive at most two factors, with widths at most its own square-root scale. For gaps four and five \emph{together} there are at most two factors, from axes three and four, each of width at most $\sqrt{n_4}$. Fix the first three gaps. As $g_4$ ranges over at most $n_4$ integers, $g_5$ is a reflected translate of $g_4$. By Cauchy--Schwarz and square summability of $\ell$, these last factors have sum $O(n_4)$, including when both are assigned to a single gap. The other three sums are independent upper bounds of the same kind. This proves the assertion even for truncated bins.

There is an exact real basis with at most a constant change in cost. Physical conjugation preserves rows and exchanges opposite magnetic signs. For a pair of different sign sectors construct the basis on just one and use $(f+\mathfrak j f)/\sqrt2$ and $(f-\mathfrak j f)/(\ii\sqrt2)$. This is orthonormal because the sectors are orthogonal. On simultaneous zero lines $\mathfrak j$ acts in the chosen ladder by the scalar $(-1)^{\sum_l h_l/2}$ followed by conjugation, from the action of $\Omega$ on the three zero weights. This scalar is fixed on each residue. The windows are real, so a common phase suffices.

Combining Proposition~\ref{longbound}, \eqref{transfer} and \eqref{rowcharge}, the sum of squared costs on one bin divided by $D$ is at most
\begin{equation}\label{bincharge}
 C\frac{R^6 n_1 n_2 n_3 n_4}{D}\,\mathcal P
 \lesssim x y z p q\,\mathcal P .
\end{equation}
Here the spin sums $\prod_l H_l$ were absorbed by $\prod_l(H_l+R)$. We used $n_5\asymp N$ and $D\asymp N^7$. All factors may be taken at representative bin scales. A single choice of angular estimate applies to a whole bin, by allowing a fixed constant in the cone condition and reducing its threshold if necessary.

\section{Summation at the endpoint}\label{sum}
We check convergence of \eqref{bincharge}. For the ordinary bound \eqref{ordinary}, denote the five depths by $X,Y,Z,P,Q$, so $x\asymp 2^{-X}$ and similarly for the other letters. One may take the integers $\lfloor\log_2 N\rfloor-\log_2 n$ and subtract their common minimum, which is bounded. There are boundedly many bins for a fixed resulting tuple. By symmetry take $P\ge Q$. Define
\begin{align*}
 w_*&=\min(Y,Z,P,Q),& U_*&=\min(Y,Z),& V_*&=\min(X,P,Q),\\
 r_*&=\min(Z,Q),& s_*&=\min(Z,P),& J_*&=\min(Z,P,Q),
\end{align*}
and
\begin{align*}
 u_*&=Y+Z+w_*+J_*-r_*-s_*,\\
 v_*&=P+Q+\min(Y,Z,P)+\min(Y,Z,Q)-r_*-s_*,\\
 e_*&=\max(0,Y-u_*,Z-u_*,P-v_*,Q-v_*).
\end{align*}
These last three are the depths of $L_u^2,L_v^2$ and the growth exponent of $E^2$, respectively. With $S=X+Y+Z+P+Q$, twice the base-two growth exponent of the ordinary charge is
\begin{equation}\label{growth}
 \begin{split}
 G={}& 2e_*+u_*+v_*+X+U_*+V_*-w_*-2S\\
 &+\max(Q-V_*,r_*)+\max(Q-V_*,s_*).
 \end{split}
\end{equation}
Every minimum of coordinates is linear on a fixed ordering cone. Hence $G$ is convex and positively homogeneous there. Its values on indicators of nonempty proper subsets, up to exchange of $p,q$, are obtained by substituting zeros and ones in \eqref{growth}.
\[
\begin{array}{c|l}
 G & \text{support}\\ \hline
 0 & pq\\
 -1 & x,\ y,\ z,\ p,\ yz,\ zp,\ ypq\\
 -2 & xy,\ xz,\ xp,\ yp,\ zpq,\ yzp,\ yzpq,\ xpq,\ xzp,\ xzpq,\ xyz\\
 -3 & xyp,\ xypq,\ xyzp
\end{array}
\]

Decompose the depth vector into nested indicators by taking successive differences in decreasing order. Let $B$ be the coefficient of $pq$ (zero if absent) and $A$ the sum of the others. Then $G\le -A$, the maximum depth is $A+B$, $B\le Q$, and $\max(X,Y,Z)\le A$. Outside the special cone, either $Q=O(1)$ or $\max(X,Y,Z)\ge 3Q/20-O(1)$. Thus $A+B\lesssim 1+A$. The charge is $O(2^{-A/2})$ and only polynomially many tuples have a given maximum depth. This gives a uniform sum.

For the special cone, \eqref{special} gives the sharper charge
\[
 x y z p q\,\mathcal P_1
 \lesssim x^{-1/2}\sqrt{l_0}\, yz\big((yU)^{-1/2}+z^{-1/2}\big)
 \lesssim l_0^{17/40}\sqrt{yz}.
\]
Here $pq/h\le l_0$, $U\ge z$, and $x\gtrsim h^{3/20}\ge l_0^{3/20}$. The $y,z$ sums converge geometrically. At each dyadic $l_0$ the larger of $p,q$ and the gap $x$ have at most $O((1+|\log l_0|)^2)$ joint choices. Summation over $l_0$ therefore costs a constant.

All labels have been assigned, including the smallest possible gaps. Summing \eqref{bincharge} proves Proposition~\ref{mean}. The real orthogonal redistribution in Section~\ref{subsec:coherent} then yields \eqref{eq:unifcoh} and completes the proof of Theorem~\ref{main}. \qed

\section{Norm profile, geodesic tubes, and spatial limits}\label{sec:consequences}

The proof of Theorem~\ref{main} gives more than the $L^1$ estimate in its statement: by \eqref{eq:unifcoh}, the constructed real orthonormal bases $\cB_k$ have uniformly bounded coherent coefficient norm $\cN_k(f)\le B$ across all degrees $k\ge1$. Here and below we restore the subscript $k$ on $v_k=Q^k/\norm{Q^k}_2$, $v_{g,k}=gv_k$, $D_k=\dim V_k$, and $\cN_k(f)=D_k\int_G|\ip{f}{v_{g,k}}|\dd g$. We record the resulting full $L^p$ norm profile and two geometric consequences for the distribution of mass.

\subsection{The full \texorpdfstring{$L^p$}{Lp} norm profile and spectral-order sums}

\begin{corollary}\label{cor:profile}
Uniformly for $k\ge1$, $f\in\cB_k$, and $1\le p\le\infty$,
\begin{equation}\label{eq:profile}
 \norm{f}_p\asymp k^{\frac{7}{2}(\frac{1}{2}-\frac{1}{p})} .
\end{equation}
\end{corollary}

\begin{proof}
The moment formula \eqref{eq:Qmoments} gives $\int_X |Q|^s\dd x\asymp(1+s)^{-7/2}$, while $\norm{Q}_\infty=1$ (as verified in Section~\ref{subsec:tubes} below). Thus $\norm{v_k}_1\asymp k^{-7/4}$ and $\norm{v_k}_\infty\asymp k^{7/4}$. Formula \eqref{eq:schur} together with \eqref{eq:unifcoh} bounds $\norm{f}_1$ and $\norm{f}_\infty$ by $B$ times these quantities. Interpolation gives the upper bound in \eqref{eq:profile}. For the conjugate exponent $p'$ the reverse estimate follows from $1=\norm{f}_2^2\le\norm{f}_p\norm{f}_{p'}$.
\end{proof}

The universal spectral estimates in \cite[Lemma~2.1]{I} also give \eqref{eq:profile} directly from Theorem~\ref{main}. In dimension eight the two powers in Sogge's spectral cluster estimate \cite{S88} are $\frac{7}{4}-\frac{7}{2p}$ and $\frac{7}{2}-\frac{8}{p}$, which agree at the critical exponent $p_c=18/7$. The first is attained by every $f\in\cB_k$ for $2<p\le p_c$; above $p_c$ the second exceeds the exponent in \eqref{eq:profile} by $\frac{7}{4}-\frac{9}{2p}$ (in particular $\norm{f}_\infty\asymp k^{7/4}\ll k^{7/2}$, in accordance with \cite{Gal,CG21,CG23}).

For any $1\le p\le 2$, let $b_p(X,M)$ be the infimum of $\sum_{j\le M}\norm{u_j}_p$ over orthonormal eigenbases in spectral order. By Sogge's estimate at $p_c=18/7$, every unit eigenfunction $u\in\cH_k$ satisfies $\norm{u}_{p_c}\lesssim k^{7/18}$, and H\"older's inequality $1=\norm{u}_2\le\norm{u}_p^\theta\norm{u}_{p_c}^{1-\theta}$ (with $\frac{1}{2}=\frac{\theta}{p}+\frac{1-\theta}{p_c}$) yields the universal lower bound $\norm{u}_p\gtrsim k^{-\frac{7}{2}(\frac{1}{p}-\frac{1}{2})}$ (compare also \cite[Lemma~2.1]{I}). Since $D_k\asymp k^7$, the $j$th frequency plus one is comparable to $j^{1/8}$. Summing \eqref{eq:profile}, with the constant mode included, gives
\[
 b_p(X,M)\asymp_p M^{1-\frac{7}{16}(\frac{1}{p}-\frac{1}{2})},\qquad
 b_1(X,M)\asymp M^{25/32}.
\]

By contrast (compare \cite{BL} on spheres), for a uniformly random real unit vector $u\in\cH_k$, transitivity makes every evaluation vector have length $\sqrt{D_k}$, by integrating its squared length. The first coordinate law on the unit sphere $S^{D_k-1}$ gives
\[
 \mathbb E\norm{u}_1=\frac{\sqrt{D_k}\,\Gamma(D_k/2)}{\sqrt\pi\,\Gamma((D_k+1)/2)}\longrightarrow\sqrt{2/\pi}.
\]
In fact, this convergence holds almost surely uniformly over all vectors of a Haar basis. For $F=\norm{u}_1-\mathbb E\norm{u}_1$, the Lipschitz constant on $S^{D_k-1}$ is at most one. Applying the sphere Poincar\'e inequality to $F$ and $F^2$ gives $\mathbb E F^2\le 1/(D_k-1)$ and $\mathbb E F^4\le 5/(D_k-1)^2$. For any fixed tolerance a union bound over the $D_k$ vectors costs $O(D_k^{-1})$, which is summable over $k$.

\subsection{Localization in geodesic tubes}\label{subsec:tubes}
For a closed geodesic $\gamma\subset X$ let $T_r(\gamma)=\{x\in X:\dist(x,\gamma)<r\}$. In the remainder of this section, $f\in V_k$ denotes any unit vector satisfying $\cN_k(f)\le B$. By \eqref{eq:schur} we have $B\ge1$, and the results apply with a single constant $B$ to every element of the constructed bases $\cB_k$.

\begin{prop}\label{prop:tube}
For every integer $m\ge1$ there are closed geodesics $\gamma_1,\ldots,\gamma_m$ such that, simultaneously for every $R>0$,
\begin{equation}\label{eq:tails}
 \int_{X\setminus\bigcup_{j=1}^m T_{R/\sqrt{k}}(\gamma_j)}
        |f|^2\dd x \ \le\ C B^2\big(m^{-1}+e^{-R^2}\big).
\end{equation}
In addition, a single tube of radius $C_B/\sqrt{k}$ contains at least $1/(4B^2)$ of the mass.
\end{prop}

Thus for $0<\eps<1$ one can capture at least $1-\eps$ of the mass in $O_B(\eps^{-1})$ tubes of radius $O_B(\sqrt{\log(2/\eps)/k})$, with locations depending on $f$ (compare the Kakeya--Nikodym tube-concentration criteria in \cite{S11,BS15}).

To identify the maximum set of $Q$, let $A$ be the $2\times 2$ complex matrix with rows $(z_1,w_1)$ and $(z_2,w_2)$, and let $s_1,s_2$ be its singular values. Right multiplication by a unit quaternion acts on the columns of $A$ by $\mathrm{SU}(2)$. We have
\[
 |Q|=2s_1s_2\le s_1^2+s_2^2\le 1.
\]
Equality requires $q_0=0$ and $A\in 2^{-1/2}\mathrm{U}(2)$. Modulo the right $\Sp(1)$-action this locus is the image $\gamma$ of the horizontal great circle
\begin{equation}\label{eq:geodesic}
 q(t)=2^{-1/2}(e^{\ii t},e^{\ii t}\mathbf j,0),\qquad 0\le t\le\pi,
\end{equation}
where coordinates are ordered $1,2,0$. Indeed $\sum_j\overline{q_j}\dot q_j=0$, the curve has unit speed, $q(\pi)=-q(0)$ closes in $\HP$, and $Q(q(t))=e^{2\ii t}$ parametrizes the quotient of the maximum set once. Every closed geodesic is a translate $\gamma_g=g\gamma$, by transitivity of $G$ on points and of the isotropy group on unit tangent vectors.

Maximizing the real inner product with all lifts of $\gamma$ by singular value decomposition in the quotient distance formula gives $\cos\dist(x,\gamma)=(s_1+s_2)/\sqrt{2}$. Hence, for $r=\dist(x,\gamma)$, $|Q|\le\cos^2 r\le e^{-r^2}$, and \eqref{eq:Qmoments} gives
\begin{equation}\label{eq:gtail}
 \int_{r\ge R/\sqrt{k}}|v_k|^2\dd x
 \le e^{-R^2}\frac{\int_X |Q|^k\dd x}{\int_X |Q|^{2k}\dd x}
 \le C e^{-R^2}.
\end{equation}

\begin{proof}[Proof of Proposition~\ref{prop:tube}]
Write $b=\cN_k(f)$ and sample $g\in G$ with probability density $D_k|\ip{f}{v_{g,k}}|/b$. Multiply $v_{g,k}$ by $b$ times the unit phase of $\ip{f}{v_{g,k}}$ to obtain a random vector $Y$. By \eqref{eq:schur}, $\mathbb E Y=f$ and $\norm{Y}_2=b$. The average of $m$ independent copies of $Y$ has expected squared $L^2$ error $(b^2-1)/m$ from $f$. Choose one realization with squared error at most $(b^2-1)/m$. Outside the union of its $m$ tubes of radius $R/\sqrt{k}$, this average has $L^2$ norm at most $C b e^{-R^2/2}$ by \eqref{eq:gtail} and the triangle inequality. Combining the two bounds gives \eqref{eq:tails} for this single realization simultaneously for all $R>0$.

Finally, $1=D_k\int_G|\ip{f}{v_{g,k}}|^2\dd g\le b\max_g|\ip{f}{v_{g,k}}|$. At a maximizing $g$, the contribution to $|\ip{f}{v_{g,k}}|$ from outside $T_{R/\sqrt{k}}(\gamma_g)$ is at most $1/(2B)$ for $R=C_B$ sufficiently large by \eqref{eq:gtail}. Applying Cauchy--Schwarz inside the tube gives the last assertion.
\end{proof}

\subsection{Spatial limits of the selected bases}\label{subsec:limits}
Let $\Gamma$ be the compact space of unoriented closed geodesics of $X$ with its quotient topology under $\pi:g\mapsto\gamma_g$. Denote by $\sigma_\gamma$ the arclength probability measure on $\gamma$. We consider weak limits on $X$ of the probability measures $|f_k|^2\dd x$ as $k\to\infty$.

\begin{prop}\label{prop:limits}
If $\norm{f_k}_2=1$ and $\cN_k(f_k)\le B$, then every weak limit of $|f_k|^2\dd x$ has the form
\begin{equation}\label{eq:atomic}
 \sum_j w_j\sigma_{\gamma_j},\qquad
 w_j>0,\quad \sum_j w_j=1,\quad \sum_j\sqrt{w_j}\le B,
\end{equation}
on a finite or countable family of distinct geodesics. Conversely, every probability measure of this form with $\sum_j\sqrt{w_j}<\infty$ occurs as the weak spatial limit of real unit eigenfunctions in $\cH_k$ with uniformly bounded coherent norm.
\end{prop}

In particular, although arbitrary geodesic-flow invariant probability measures arise as quantum limits on compact rank-one symmetric spaces and Zoll manifolds \cite{JZ,Mac}, no sequence chosen one vector at a time from the constructed bases $\cB_k$ at increasing levels can equidistribute in position: every limit gives full mass to a set of volume zero. Moreover, at least one geodesic in \eqref{eq:atomic} has weight at least $B^{-2}$, since $\sum_j w_j\le\sqrt{\max_j w_j}\sum_j\sqrt{w_j}$. The converse allows the eigenfunctions to vary freely within their levels and does not prescribe the limits of a particular basis.

\begin{proof}[Proof of Proposition~\ref{prop:limits}]
For a smooth test function $a\in C^\infty(X)$ put $\bar a(\gamma)=\int_X a\dd\sigma_\gamma$. We first show, uniformly in $g\in G$ and unit $u\in V_k$, that
\begin{equation}\label{eq:average}
 \left|\ip{(a-\bar a(\gamma_g))v_{g,k}}{u}\right|
 \le C k^{-1/2}\norm{a}_{C^1}.
\end{equation}
By translation invariance it suffices to treat $\gamma$. Because $q(\pi)=-q(0)$ in \eqref{eq:geodesic}, the function $t\mapsto a(q(t))$ is $\pi$-periodic and admits a smooth $\pi$-periodic zero-mean primitive $b$ with $b'(t)=a(q(t))-\bar a(\gamma)$. Extend $b$ constantly in normal coordinates near $\gamma$ and cut it off smoothly in a fixed tubular neighborhood where $Q\ne0$; then $\norm{b}_{C^2}\le C\norm{a}_{C^1}$.

Use the positive Laplacian $\Delta$ and the complex bilinear extension of the metric in gradient products. Since $u$ and $v_k$ have the same eigenvalue,
\[
 0=\ip{[\Delta,b]v_k}{u}
   =\ip{(\Delta b)v_k-2k\,c\,v_k}{u},\qquad
 c=\frac{\nabla b\cdot\nabla Q}{Q},
\]
where $c$ is extended by zero off the tube. On $\gamma$ we have $c=2\ii(a-\bar a(\gamma))$ because $\nabla b$ is tangential with length $b'(t)$ and $Q(q(t))=e^{2\ii t}$. The difference between $c$ and $2\ii(a-\bar a(\gamma))$ on $X$ is at most $C\norm{a}_{C^1}\dist(x,\gamma)$ by the mean value theorem. The Gaussian tail \eqref{eq:gtail} gives $\norm{\dist(\cdot,\gamma)v_k}_2\lesssim k^{-1/2}$, and the commutator identity yields \eqref{eq:average}.

For each $f_k$ define two positive measures on $G$ by
\[
 \dd\mu_k=D_k|\ip{f_k}{v_{g,k}}|^2\dd g,\qquad
 \dd\nu_k=D_k|\ip{f_k}{v_{g,k}}|\dd g,
\]
of total masses $1$ and $\cN_k(f_k)\le B$. Inserting \eqref{eq:average} into \eqref{eq:schur} gives
\begin{equation}\label{eq:recover}
 \left|\int_X a|f_k|^2\dd x-\int_G \bar a(\gamma_g)\dd\mu_k(g)\right|
 \le C B k^{-1/2}\norm{a}_{C^1}.
\end{equation}
Along a subsequence for which $|f_k|^2\dd x$ converges weakly, pass to a further subsequence so that $\mu_k\to\mu$ and $\nu_k\to\nu$ weakly on the compact group $G$. By \eqref{eq:recover} and density of smooth functions, the spatial limit is the mixture of the measures $\sigma_\gamma$ with mixing law $\pi_*\mu$.

The highest tensor in the $k$th Cartan power of $V_1$ is $v_1^{\otimes k}$. The equivariant multiplication map sends this line to the line of $Q^k$, and its restriction to the generated irreducible module is a scalar times a unitary map onto $V_k$ by the highest-weight identification of Section~\ref{subsec:coherent}. In particular,
\[
 |\ip{v_{g,k}}{v_{h,k}}|=K(g,h)^k,\qquad
 K(g,h)=|\ip{v_{g,1}}{v_{h,1}}|\le 1.
\]
Equality $K(g,h)=1$ forces $v_{g,1}$ and $v_{h,1}$ to agree up to a phase and hence to share the same maximum set, so $\{K(g,h)=1\}\subseteq\{\pi(g)=\pi(h)\}$. For every continuous $F\ge0$ on $\Gamma$, equation \eqref{eq:schur} yields
\[
 \int_G F(\pi(g))\dd\mu_k(g)
 \le \iint_{G\times G} F(\pi(g))K(g,h)^k\dd\nu_k(g)\dd\nu_k(h).
\]
For fixed $m$ and $k\ge m$, replace $K^k$ on the right by $K^m$. Weak convergence of $\nu_k\otimes\nu_k$ on $G\times G$ applies to the continuous integrand $F(\pi(g))K(g,h)^m$. Letting $k\to\infty$ and then $m\to\infty$ by dominated convergence, and setting $\rho=\pi_*\nu$, we obtain
\[
 \int_\Gamma F\dd(\pi_*\mu)
 \le \iint_{\pi(g)=\pi(h)} F(\pi(g))\dd\nu(g)\dd\nu(h)
 = \sum_{\gamma:\,\rho\{\gamma\}>0} F(\gamma)\rho\{\gamma\}^2.
\]
Thus $\pi_*\mu$ is purely atomic, and each atom $\gamma_j$ of weight $w_j=(\pi_*\mu)\{\gamma_j\}>0$ satisfies $\sqrt{w_j}\le\rho\{\gamma_j\}$. Summing over $j$ gives $\sum_j\sqrt{w_j}\le\rho(\Gamma)\le B$, proving \eqref{eq:atomic}.

For the converse, choose for each geodesic $\gamma$ a representative $g\in G$ with $\pi(g)=\gamma$ and set $r_{\gamma,k}=\sqrt{2}\,\mathrm{Re}\,v_{g,k}\in\cH_k$. Since the highest and lowest lines are orthogonal for $k\ge1$, $r_{\gamma,k}$ is a real unit vector. Expanding $|r_{\gamma,k}|^2=|v_{g,k}|^2+\mathrm{Re}(v_{g,k}^2)$ and applying \eqref{eq:average} both to $u=v_{g,k}$ and to $u=\overline{v_{g,k}}$ (using $\ip{v_{g,k}}{\overline{v_{g,k}}}=0$) shows that $|r_{\gamma,k}|^2\dd x\to\sigma_\gamma$ weakly. Moreover, putting $s=\lfloor k/2\rfloor$ and $D_0=1$, Schur orthogonality gives
\[
 \cN_k(v_{g,k})\le D_k\int_G K(g,h)^{2s}\dd h = D_k/D_s\lesssim 1,
\]
and physical conjugation preserves $\cN_k$, so $\cN_k(r_{\gamma,k})\lesssim 1$. For distinct geodesics $\gamma\ne\gamma'$, any weak limit of the signed measures $r_{\gamma,k}r_{\gamma',k}\dd x$ is absolutely continuous with respect to both $\sigma_\gamma$ and $\sigma_{\gamma'}$ by Cauchy--Schwarz; since distinct closed geodesics intersect only in isolated points, $\sigma_\gamma$ and $\sigma_{\gamma'}$ are mutually singular, so $r_{\gamma,k}r_{\gamma',k}\dd x\to 0$ weakly.

Given weights $w_j>0$ with $\sum_j w_j=1$ and $\sum_j\sqrt{w_j}<\infty$, the series $h_k=\sum_j\sqrt{w_j}\,r_{\gamma_j,k}$ converges absolutely in $L^2(X)$ with uniformly small tails and $\cN_k(h_k)\le C\sum_j\sqrt{w_j}$. The finite partial sums and the mixed-product cancellation yield $|h_k|^2\dd x\to\sum_j w_j\sigma_{\gamma_j}$ weakly, whence $\norm{h_k}_2\to 1$. Normalizing $h_k/\norm{h_k}_2$ for large $k$ completes the proof.
\end{proof}

\end{document}